\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\lean}[1]{\texttt{#1}}
\title{Certifying $k$-Vertex-Connectivity\\ with Polylogarithmic Labels}
\hypersetup{pdftitle={Certifying k-Vertex-Connectivity with Polylogarithmic Labels},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a proof labelling scheme a prover gives every vertex of a connected graph a label, and every vertex accepts or rejects after it has seen its own label and the labels of its neighbours. We give a scheme for $k$-vertex-connectivity with labels of $O((k\log n+k^2)\log n)$ bits on $n$-vertex graphs, for every $k\ge2$. For constant $k$ this is $O(\log^2 n)$ bits. The previous best bound for $k\ge5$ is $O(k^3\sqrt n\log^{2.5}n)$ bits and depends on the Itai-Zehavi conjecture on independent spanning trees. Our scheme uses no conjecture. Every vertex has a rank, and the labels describe $k$ paths from each vertex to vertices of larger rank. The ranks come from a lemma on sets that are early in almost every one of many orders, a case of the existence of approximately stable committees, for which we give a short proof. The scheme, its soundness, the existence of the labels and their size are proved in Lean without further hypotheses.
\end{abstract}

\section{Introduction}

In a \emph{proof labelling scheme} for a graph property, a prover gives every vertex of a connected $n$-vertex graph $G$ a label. Every vertex sees its own identifier and label and those of its neighbours, and accepts or rejects. If $G$ has the property, some labelling makes all vertices accept. If not, at least one vertex rejects under every labelling. Identifiers are distinct numbers from $[n^{O(1)}]$. A graph is \emph{$k$-vertex-connected} if it has more than $k$ vertices and stays connected after the removal of any fewer than $k$ vertices.

Labels of $O(\log n)$ bits suffice for $k\le3$~\cite{bfp}, and it was asked in~\cite{bfp} whether $O(\log n)$ bits suffice for any $k\ge4$ (Open Question~58). For $k=4$ they do~\cite{four}. For larger $k$ the previous approach certifies independent spanning trees~\cite{cert}. Such trees exist if the Itai-Zehavi conjecture~\cite{iz} holds for $k$, and the labels have $O(k^3\sqrt n\log^{2.5}n)$ bits.

\begin{theorem}\label{thm:main}
For every $k\ge2$, $k$-vertex-connectivity has a proof labelling scheme with labels of $O((k\log n+k^2)\log n)$ bits.
\end{theorem}

For constant $k$ this is $O(\log^2n)$, and for $k\ge\log n$ it is $O(k^2\log n)$. Table~\ref{tab} compares the bounds, to our knowledge the best known ones. With one round of random questions to the prover, $O(k\log n)$ bits suffice for $k\le n^{1-\delta}$ and constant $\delta>0$~\cite{ip}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
$k$-vertex-connectivity, $k\ge5$ & Label size in bits & Hypothesis\\
\midrule
Previous best bound~\cite{cert} & $O(k^3\sqrt n\cdot\log^{2.5}n)$ & Itai-Zehavi conjecture for $k$\\
This paper & $O((k\log n+k^2)\log n)$ & none\\
Lower bound~\cite{cert} & $\Omega((\log n)/k)$ & none\\
\bottomrule
\end{tabular}
\caption{Deterministic certification of $k$-vertex-connectivity.}\label{tab}
\end{table}

\paragraph{Idea.} Give every vertex a rank. If every vertex outside a small set $F$ has $k$ paths to $k$ vertices of larger rank that share only their start, then after the removal of fewer than $k$ vertices every vertex can still climb to $F$ (Lemma~\ref{lem:sound}). The labels describe these paths, so a vertex needs one record for each path through it. In a $k$-connected graph such paths exist for many choices of the ranks by Menger's theorem. The ranks have to be chosen such that no vertex is on many of the paths. For this we build a chain of vertex sets, each at most half as large as the one before, and cut the paths of one set where they meet the next one for the first time. Lemma~\ref{lem:select} says that the next set can be chosen such that few paths visit any given vertex before they are cut.

\paragraph{Formal verification.} Theorem~\ref{thm:main} is proved in Lean~4 with Mathlib, with explicit constants and without further hypotheses (Section~\ref{sec:lean}).

\section{Ranks and fans}\label{sec:fans}

A \emph{$k$-fan} from $v$ to a set $L$ with $v\notin L$ consists of $k$ paths that start at $v$, share only $v$, and end at $k$ distinct vertices of $L$, which are their only vertices in $L$. Its \emph{inner} vertices are those other than $v$ and the $k$ ends.

\begin{lemma}\label{lem:sound}
Let every vertex $v$ of $G$ have a number $\rank(v)$, and let $F$ be a set of vertices such that
\begin{enumerate}[(1)]
\item for every $v\notin F$ there are $k$ paths from $v$ that share only $v$ and end at $k$ distinct vertices of larger rank than $v$,
\item for any two vertices $a,b\in F$ that are not adjacent there are $k$ paths from $a$ that share only $a$ and end at $k$ distinct neighbours of $b$.
\end{enumerate}
Then no set $S$ of at most $k-1$ vertices disconnects $G$.
\end{lemma}

\begin{proof}
Let $K$ be a component of $G-S$, and let $v\in K$ have the largest rank in $K$. If $v\notin F$, then at most $k-1$ of its $k$ paths meet $S$. The remaining path stays in $K$, and its end has larger rank, a contradiction. So $K$ contains a vertex of $F$. If there were two components, they would contain vertices $a,b\in F$, which are not adjacent. One of the $k$ paths from $a$ to neighbours of $b$ would avoid $S$ and end in the component of $a$. But $b$ is not in $S$, so the end is in the component of $b$, a contradiction.
\end{proof}

\paragraph{The scheme.} The label of a vertex $x$ contains
\begin{itemize}
\item a list of $k$ identifiers $b_1,\dots,b_k$, which defines $F$,
\item the rank of $x$, and for each $j$ one bit that tells whether $x$ is a neighbour of $b_j$,
\item a number of \emph{records}. A record belongs to a \emph{key}: $(v)$ for the paths of condition (1) from $v$, and $(a,j)$ for the paths of condition (2) from $a$ to neighbours of $b_j$. It contains the key, the rank of $v$ or $a$, the distance from $x$ to the end along the path, the next vertex, and the end.
\end{itemize}
Exactly the vertices on the $k$ paths of a key other than the origin and the ends hold a record for it. A vertex $y$ is a \emph{target} for the key $(v)$ and the rank $\rho$ if $\rank(y)>\rho$, and for the key $(a,j)$ if its bit $j$ is $1$.

Every vertex $x$ checks the following.
\begin{enumerate}[label=(C\arabic*)]
\item\label{c1} Its degree is at least $k$, its list is equal to the lists of its neighbours, and its $k$ bits are correct.
\item\label{c2} It has at most one record for each key, and none for a key with origin $x$.
\item\label{c3} For each record, the next vertex $y$ is a neighbour. Either $y$ is the end, $y$ is a target for the key and the recorded rank, and $y$ has no record for the key; or $y$ has a record for the key with the same end, the same rank and a smaller distance.
\item\label{c4} If $x$ is not in the list, it has $k$ neighbours $u_1,\dots,u_k$ that lead to $k$ different ends for the key $(x)$. Here $u_i$ leads to $u_i$ if it is a target for $(x)$ and $\rank(x)$ and has no record for $(x)$, and it leads to the end in its record for $(x)$, if it has one with the rank of $x$.
\item\label{c5} If $x=b_i$ and $b_j$ is neither $x$ nor a neighbour of $x$, the same holds for the key $(x,j)$.
\end{enumerate}

\begin{lemma}
If all vertices accept, $G$ is $k$-vertex-connected.
\end{lemma}

\begin{proof}
All lists are equal, since $G$ is connected. Let $S$ be a set of at most $k-1$ vertices, and let $v\notin S$ be a vertex to which \ref{c4} or \ref{c5} applies. Every vertex $x$ is on a path to at most one end $e$: the end in its record, or $x$ itself if it has no record for the key. So one of the $k$ ends, say $e$, belongs to no vertex of $S$. Following the next vertices from the neighbour that leads to $e$, the distances decrease and the end and the rank stay the same. So the path reaches $e$, and it avoids $S$. As the recorded rank is the rank of $v$, the end $e$ is a target for the key and the rank of $v$. This is what the proof of Lemma~\ref{lem:sound} uses. Each component of $G-S$ therefore contains a vertex of the list, and the proof of Lemma~\ref{lem:sound} shows that $G-S$ is connected. By \ref{c1}, $n\ge k+1$. So $G$ is $k$-vertex-connected.
\end{proof}

A record takes $O(\log n)$ bits. It remains to choose ranks and paths such that every vertex is on few paths.

\section{A small set that is early in almost every order}\label{sec:select}

\begin{lemma}[selection]\label{lem:select}
Let $N$ rankings of the vertices be given, where ties are allowed, and let $c>0$. There is a set $P$ of at most $24N/c$ vertices such that for every vertex $w$ at most $c$ of the rankings put $w$ strictly before all vertices of $P$.
\end{lemma}

This is a case of the theorem of~\cite{committee} that approximately stable committees exist. The proof for this case is short.

\begin{proof}
\emph{A random list.} Let $K\ge0$. We claim that there is a probability distribution on lists $s$ of $K$ vertices such that for every $w$ the expected number of rankings that put $w$ strictly before all of $s$ is at most $N/(K+1)$. By the minimax theorem it is enough to find, for every distribution $y$ on the vertices $w$, a distribution on lists for which this holds on average over $w$. Take $K$ independent samples of $y$ as the list. Then $w$ and the list are $K+1$ independent samples of $y$, and in each ranking $w$ is strictly before the $K$ others with probability at most $1/(K+1)$, by symmetry.

\emph{One round.} Let $K\ge1$; for $K=0$ the claim of this step is trivial with the empty list. Let $s'$ be a random list from this distribution. Call a list $s$ \emph{good} for a ranking if with probability at most $1/2$ some vertex of $s'$ is strictly before all of $s$. Every ranking has good lists of total probability at least $1/2$: otherwise let $s$ be a bad list whose first vertex is as early as possible. Only good lists have a vertex strictly before all of $s$, so this happens with probability below $1/2$, and $s$ is good, a contradiction. So some list $s$ is good for at least $N/2$ rankings. Let $w$ be strictly before all of $s$ in such a ranking. Then $w$ is strictly before all of $s'$ with probability at least $1/2$. So at most $2N/(K+1)$ of these rankings put $w$ strictly before all of $s$.

\emph{All rounds.} Use induction on $N$, where $N=0$ is trivial. Take one round with $K=\floor{8N/c}$, so that $2N/(K+1)<c/4$. Apply the lemma to the remaining at most $N/2$ rankings with $3c/4$ in place of $c$. In total at most $c/4+3c/4=c$ rankings put $w$ strictly before all chosen vertices, and their number is at most $8N/c+24(N/2)/(3c/4)=24N/c$.
\end{proof}

\section{Labels of a \texorpdfstring{$k$}{k}-connected graph}\label{sec:complete}

Let $G$ be $k$-vertex-connected, and fix a set $Z$ of $k$ vertices.

\paragraph{Levels.} Put $L_0=V$. Let $L_i\supseteq Z$ be given with $n_i=\abs{L_i}>4k$. By Menger's theorem every $v\in L_i-Z$ has a $k$-fan to $Z$. Together these are at most $kn_i$ paths. Let each path rank its vertices other than the origin in the order in which they occur on it, and put the origin and all vertices that are not on the path last. Apply Lemma~\ref{lem:select} with $c=96k$. It gives a set $P$ of at most $n_i/4$ vertices. Put $L_{i+1}=Z\cup P$. Then
\[\abs{L_{i+1}}\le k+n_i/4\le n_i/2.\]
For $v\in L_i-L_{i+1}$ cut each path of its fan at its first vertex in $L_{i+1}$. This gives a $k$-fan from $v$ to $L_{i+1}$. If $w$ is an inner vertex of the new fan, then a path of the old fan visits $w$ before all vertices of $P$. By the choice of $P$, every vertex is an inner vertex of at most $96k$ of these fans.

Stop at the first $s$ with $\abs{L_s}\le4k$, and let $T=L_s$. Then $s\le\log_2n$. For a vertex $v\notin T$ let $\rank(v)$ be the largest $i$ with $v\in L_i$. Its fan to $L_{i+1}$ ends at vertices of larger rank. So every vertex is an inner vertex of at most $96k\log_2n$ of the fans of vertices outside $T$.

\paragraph{The last levels.} The set $T$ contains $Z$, so $\abs T\ge k$. Give the vertices of $T$ the different ranks $s,s+1,\dots$, and let $F$ be the $k$ vertices of largest rank. For $v\in T-F$ there are at least $k$ vertices of $T$ with larger rank. By Menger's theorem $v$ has a $k$-fan to this set. These are at most $4k$ fans. Let $a,b\in F$ be not adjacent. Since $b$ has at least $k$ neighbours, $a$ has a $k$-fan to the set of neighbours of $b$. There are at most $k(k-1)$ ordered pairs.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every vertex holds at most one record for each fan. So it holds at most
\[96k\log_2n+4k+k(k-1)=O(k\log n+k^2)\]
records of $O(\log n)$ bits, and the list and the $k$ bits take $O(k\log n)$ bits. All checks are satisfied. Together with Section~\ref{sec:fans} this proves the theorem.
\end{proof}

\section{Lean and script}\label{sec:lean}

The Lean files (Lean~4 with Mathlib) use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}, and no theorem in them has an unproved premise.
\begin{itemize}
\item \lean{Label}, \lean{Accepts}, \lean{RecCheck} and \lean{StartCheck}: the labels and the checks \ref{c1} to \ref{c5}. The vertices have distinct identifiers from an arbitrary set $I$, and a label may name identifiers that belong to no vertex.
\item \lean{main}: for $k\ge1$ and distinct identifiers, a connected graph with $n$ vertices is $k$-vertex-connected if and only if there are labels that all vertices accept, with at most $96k\floor{\log_2n}+4k+k^2$ records each and with numbers up to $n$. The theorem \lean{soundness} holds for every number of records and every range of the numbers.
\item \lean{card\_label\_le}: if the number of identifiers, $k+1$ and the range of the numbers are at most $2^L$, a label with at most $B$ records fits into $L+k(L+1)+B(6L+1)$ bits. \lean{main\_bits} joins this count with \lean{main}. For $k<n$ and identifiers from $[n^{O(1)}]$ one can take $L=O(\log n)$, which gives $O((k\log n+k^2)\log n)$ bits.
\item \lean{select}: Lemma~\ref{lem:select}. The minimax theorem is in Mathlib.
\item \lean{Tight.exists\_seq}: the fan form of Menger's theorem, derived from Hall's theorem, which is in Mathlib.
\item \lean{exists\_level} and \lean{exists\_ranks}: the levels of Section~\ref{sec:complete}. Here $F=Z$, and the vertices of $F$ share the largest rank.
\item \lean{cycle\_four\_accepts} and \lean{bowtie\_rejects}: for $k=2$ the cycle with four vertices has such labels. The graph of two triangles with a common vertex is not $2$-connected although all degrees are at least $2$, and under every labelling at least one vertex rejects.
\end{itemize}

A script goes through all connected graphs with at most $6$ vertices and all $k\le4$ with $k<n$, and checks that ranks, a set $F$ of $k$ vertices and paths as in Lemma~\ref{lem:sound} exist if and only if the graph is $k$-vertex-connected. It also constructs the labels of Section~\ref{sec:complete} on several families of graphs, with $8k$ in place of $96k$ and a local search for $P$, and runs the local check at every vertex. The Lean files and the script are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/k-connectivity-certification}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the Lean files and the check scripts, and to draft the text.

\end{document}